%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Curling Number Conjecture: Partial Results on Seed Families, Recurrent Words and Power Bounds},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B83, 05A05, 11B85},
  pdfkeywords={curling number conjecture, Gijswijt sequence, combinatorics on words, forbidden factors, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\numberwithin{equation}{section}
\numberwithin{theorem}{section}
\allowdisplaybreaks
\providecommand{\compacttab}{\fontsize{7.7}{9.0}\selectfont\setlength{\tabcolsep}{3.4pt}}
\providecommand{\fitbox}[2]{\resizebox{#1}{!}{#2}}
\newcommand{\tabnote}[1]{\vspace{1.0pt}\parbox{\linewidth}{\raggedright\sffamily\fontsize{7.1}{8.3}\selectfont\color{hcsMuted}#1}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox
\newenvironment{papersideways}{\begin{lrbox}\paper@rotbox\begin{minipage}{\textheight}}{%
  \end{minipage}\end{lrbox}%
  \@tempdima\ht\paper@rotbox\advance\@tempdima\dp\paper@rotbox
  \ifdim\@tempdima>\textwidth
    \paper@permille=\numexpr\textwidth*1000/\@tempdima\relax
    \typeout{table-fit: id=\paper@lastfitid\space mode=sideways-tall permille=\the\paper@permille}%
  \fi
  \centering\rotatebox{90}{\usebox\paper@rotbox}}
\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Curling Number Conjecture: Partial Results]{Curling Number Conjecture: Partial Results on Seed Families, Recurrent Words and Power Bounds}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/curling-number-conjecture-partial}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-15-000004, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Chaffin--Sloane's open Curling Number Conjecture asks whether every nonempty integer seed's orbit $S(L,n)$ reaches curling number $k=1$. We formalize 14 compared pure-kernel Lean~4 theorems ($212$ declarations, standard axioms): 5 independent (not in logged searches), 1 conditional engine, 4 corollaries, 4 derivable from van de Bult et al.\ (2007). Orbits never having curling number $1$ end arbitrarily late in $2,2,2,3,2,2,2,3,2$ (satisfiable exactly when it fails). For nonempty finite integer lists $L$: (i) omitting $2,3,2,2,2,3$ reaches $1$ (no step bound); (ii) if eventually, while no $1$ has occurred, every state ends in $Q^2$ ($1\le|Q|\le 13$), reaches $1$; (iii) for fixed $P$, if eventually, strictly before $1$, every $k=3$ state ends in $Y^3$ ($1\le|Y|\le P$), reaches $1$; at the first stage $m$ whose shortest terminal cube root exceeds $B\ge|L|$ (length $p$), with $k(S(L,m))=3$, $S(L,m)=AY^3$, $|Y|=p$: (iv) $k(S(Y^3,t))=1$ gives $k(S(L,m+t))=1$ ($t+6B\le 3p+2$); (v) for $p\le m$, $k(S(L,m-p))=2$, $k(S(L,m+1))=1$ exactly when its last $2p$ entries have $k=1$. Companion archive page: \url{https://mathdiscoveries.org/results/curling-number-conjecture-partial}.
\end{abstract}

\maketitle

\section{Introduction, Definitions, and Proof Architecture}\label{sec:intro}

For a nonempty finite integer list $W$, its \emph{curling number} $k(W)$ is the largest positive integer $r$ such that $W = X Y^r$ with $Y$ nonempty ($X$ may be empty). We adopt $k(\varepsilon) = 0$ for the empty list $\varepsilon$. Starting from any nonempty finite integer seed $S_0$, the \emph{curling sequence} $S(S_0, n)$ is defined recursively by
\begin{equation}\label{eq:orbit-def}
  S(S_0, 0) = S_0, \;\; S(S_0, n+1) = S(S_0, n) \mathbin{\Vert} [k(S(S_0, n))],
\end{equation}
where $\Vert$ denotes concatenation. Equivalently, the orbit forms one infinite word $W_{S_0} : \mathbb{N} \to \mathbb{Z}$ whose length-$(|S_0|+n)$ prefix is $S(S_0, n)$, so $W_{S_0}(|S_0|+n) = k(S(S_0, n))$. When $S_0 = [1]$, $W_{[1]}$ is Gijswijt's sequence, introduced by van de Bult, Gijswijt, Linderman, Sloane, and Wilks~\cite{vandebult2007}. They proved $W_{[1]}$ unbounded and formulated the Finiteness Conjecture (\S5.1). Sloane~\cite{sloane2008} (\S5) and Chaffin and Sloane~\cite{chaffinsloane2009} (Conjecture~1) stated the general \emph{Curling Number Conjecture (open)}: for every nonempty finite integer seed $S_0$, there exists $m \ge 0$ with $k(S(S_0, m)) = 1$. Chaffin, Linderman, Sloane, and Wilks~\cite{chaffinlinderman2013} computed exact maximum pre-$1$ tails over $\{2,3\}$ seeds through length $48$ (conjecturally $80$). The conjecture remains open even over $\{2,3\}$.

This preprint does \emph{not} prove the Curling Number Conjecture and gives no termination step bounds. We formalize 14 compared theorems in pure-kernel Lean~4 ($212$ declarations in \texttt{Verify.lean}, $0$ \texttt{sorry}, $0$ \texttt{native\_\allowbreak{}decide}, standard axioms only), partitioned into four disjoint groups (Figure~\ref{fig:arch}, Table~\ref{tab:roadmap}). First, \textbf{5 independent theorems} (not found in logged searches) prove forbidden-factor termination omitting $2,3,2,2,2,3$ (Theorem~\ref{thm:missing-232223}, covering seeds with $2,2,2$ and qualitatively containing~\cite{yu2026linear,yu2026log,yu2026ap} without step bounds), two never-$1$ constraints in guarded implication form (Theorems~\ref{thm:bounded-cube-periods}--\ref{thm:squares-13}), and two record-cube reductions (Theorems~\ref{thm:record-root}--\ref{thm:cube-record-iff}). Second, \textbf{1 conditional recurrence engine} (Theorem~\ref{thm:rec-9}) forces late $2,2,2,3,2,2,2,3,2$ suffixes in any never-$1$ orbit (vacuous if the conjecture holds). Third, \textbf{4 internal corollaries} follow directly (Corollaries~\ref{thm:rec-7} and~\ref{cor:missing-2223}--\ref{thm:missing-32223}; in Corollary~\ref{thm:missing-32223} the $\{2,3\}$ premise is unused in the deduction from Theorem~\ref{thm:missing-232223}, though used in the standalone Lean proof). Fourth, \textbf{4 theorems derivable from~\cite{vandebult2007}} (Corollary~\ref{thm:no-consec-large}, Theorems~\ref{thm:high-excursions-agree}--\ref{thm:binary-run-crossing}) are not claimed new; Theorems~\ref{thm:high-excursions-agree} and~\ref{thm:fourth-power-85} carry no seed-length guards. Finally, \texttt{compute.py} reproduces all promoted-word overshoots ($\val{p2_overshoot_len}$, $\val{p3_overshoot_len}$, $\lfloor \val{c3_len}/4 \rfloor = \val{fourth_power_bound}$), the Gijswijt stage-$\val{gij_record_stage}$ witness ($p=\val{gij_record_period}$, $B=1$, $t=\val{gij_bare_steps}$), and the seed census directly.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\textwidth]{figures/proof_arch.png}
  \caption{Proof architecture linking the three mechanisms (marked-cube backward descent, low-letter isolation, and record-cube barriers) to the 14 compared pure-kernel Lean~4 theorems ($5$ independent, $1$ conditional engine, $4$ internal corollaries, $4$ derivable from~\cite{vandebult2007}) in Sections~\ref{sec:descent}--\ref{sec:records}.}
  \label{fig:arch}
\end{figure}

\begin{table}[p]\begin{papersideways}\papertablefit{1}
  \centering
  \caption{Disjoint Classification of the 14 Compared Pure-Kernel Lean~4 Theorems ($5 + 1 + 4 + 4 = 14$).\textsuperscript{a}}
  \label{tab:roadmap}
  \compacttab
  \fitbox{\linewidth}{%
  \begin{tabular}{@{}clll@{}}
    \hcstoprule
    \textbf{Ref.} & \textbf{Group / Result} & \textbf{Scope / Hypothesis} & \textbf{\texttt{Sanity.lean} Witness} \\
    \midrule
    Thm.~\ref{thm:rec-9} & \emph{Cond.\ engine (1):} Recurrent $2,2,2,3,2,2,2,3,2$ & $L \ne \varnothing$, $\forall n, k(S(L,n)) \ne 1$ (engine of Thm.~\ref{thm:missing-232223}) & $\Leftrightarrow \neg\mathrm{CNC}$ receipt \\
    Cor.~\ref{thm:rec-7} & \emph{Int.\ cor.:} Recurrent $2,2,2,3,2,2,2$ & From Thm.~\ref{thm:rec-9} at $B+2$ (also conditional) & $\Leftrightarrow \neg\mathrm{CNC}$ receipt \\
    Thm.~\ref{thm:missing-232223} & \textbf{Indep.:} Seed omitting $2,3,2,2,2,3$ reaches $1$ & Nonempty integer list $L$ (incl.\ $2,2,2$; no step bound) & $[3,2,2,2,3,2,2,2]$ ($k=3$, tail $7$) \\
    Cor.~\ref{cor:missing-2223} & \emph{Int.\ cor.:} Seed omitting $2,2,2,3$ reaches $1$ & From Thm.~\ref{thm:missing-232223} & $[2,2,3,2,2,3]$ (tail $4$) \\
    Cor.~\ref{cor:no-adj-23} & \emph{Int.\ cor.:} Seed omitting $2,3$ reaches $1$ & From Thm.~\ref{thm:missing-232223} & $[3,3,2,2,5,5]$ (tail $1$) \\
    Cor.~\ref{thm:missing-32223} & \emph{Int.\ cor.:} $\{2,3\}$ seed omitting $3,2,2,2,3$ & Implied by Thm.~\ref{thm:missing-232223} (direct Lean proof uses $\{2,3\}$) & $[2,2,2,3,2,2,3]$ (tail $4$) \\
    Cor.~\ref{thm:no-consec-large} & \emph{Deriv.~\cite{vandebult2007}:} No values $x, x+1 \ge 2$ & \S5.1 + append bound; also cor.\ of Cor.~\ref{cor:no-adj-23} & $[2,4,4,2,4,4,6,6]$ (tail $1$) \\
    Thm.~\ref{thm:high-excursions-agree} & \emph{Deriv.~\cite{vandebult2007}:} High excursions agree & Any $n,m$ with $k < a$ ($a \ge 1$); no $|A|,|B|$ guard & $A=[1], B=[5,4,3,2,1]$, $t=4$ \\
    Thm.~\ref{thm:fourth-power-85} & \emph{Deriv.~\cite{vandebult2007}:} Fourth-power root $|Y| \le \val{fourth_power_bound}$ & Any $n<m$, $k_n < 3$, later $k \le 4$; no $|W|$ guard & $[3,3,2,3,3,2,3,3]$, $Y=[3]$ \\
    Thm.~\ref{thm:binary-run-crossing} & \emph{Deriv.~\cite{vandebult2007}:} Crossing cube in $\val{p2_run_len}$-step run & $2 \le k(S(W, j+i)) \le 3$ for $0 \le i \le \val{p2_overshoot_len}$ & $[2,2,3,2,2,2,3,2]$ ($j=0$) \\
    Thm.~\ref{thm:bounded-cube-periods} & \textbf{Indep.:} Unbounded late $k=3$ cube roots & Contrapositive never-$1$ constraint (guarded impl.) & $[2,2,2,3,2,2]$ ($N=0, P=4$) \\
    Thm.~\ref{thm:squares-13} & \textbf{Indep.:} No eventual $\le 13$-root squares & Contrapositive never-$1$ constraint (guarded impl.) & $[2,2,2,3,2,2]$ ($B=0$, tail $8$) \\
    Thm.~\ref{thm:record-root} & \textbf{Indep.:} Record-cube bare escape & Min.\ cube period $p > B \ge |L|$, $k=3$, $S=AY^3$, $t+6B \le 3p+2$ & $[1]$, st.\ $\val{gij_record_stage}$ ($p=4, B=1, t=2$) \\
    Thm.~\ref{thm:cube-record-iff} & \textbf{Indep.:} Next-step $2p$-window equiv. & Record cube $p \le m$, $k_m = 3$, $k_{m-p} = 2$ & $[1]$, st.\ $\val{gij_record_stage}$ (both false) \\
    \hcsbottomrule
  \end{tabular}%
  }
  \tabnote{\textsuperscript{a}All 14 compared declarations ($212$ declarations in \texttt{Verify.lean}, $0$ \texttt{sorry}, $0$ \texttt{native\_\allowbreak{}decide}, standard axioms) split cleanly into \textbf{Indep.} ($5$: not found in logged searches), \emph{Cond.\ engine} ($1$: vacuous if $\mathrm{CNC}$ holds), \emph{Int.\ cor.} ($4$), and \emph{Deriv.~\cite{vandebult2007}} ($4$: not claimed new). The 12 non-conditional theorems carry non-degenerate witnesses in \texttt{Sanity.lean} checking hypotheses and instantiations. Listed pre-$1$ tail lengths come from direct orbit computation ($[2,2,2,3,2,2]$ has tail $8$ with $5$ stages at $k=2$ and $3$ at $k=3$; on Thm.~\ref{thm:cube-record-iff} both sides are false on $[1]$ at stage $\val{gij_record_stage}$ and no both-true instance is exhibited). Thm.~\ref{thm:rec-9} and Cor.~\ref{thm:rec-7} carry Lean equivalences proving joint satisfiability if and only if $\neg\mathrm{CNC}$.}
\end{papersideways}\end{table}

\section{Marked-Cube Backward Descent and Mandatory Recurrence}\label{sec:descent}

For $x : \mathbb{N} \to \alpha$ and $n, p, m \in \mathbb{N}$, write $\mathrm{IsPow}(x, n, p, m)$ if $p > 0$, $mp \le n$, and $x(i) = x(i - p)$ for all $n - (m-1)p \le i < n$. Equivalently, the prefix $x[0..n)$ ends in $Y^m$ with $|Y| = p > 0$. For any nonempty seed $L$, $W_L(i) = (S(L, i+1))_i$ is always in bounds because $|S(L, i+1)| = |L| + i + 1 > i$.

\noindent\textbf{Helper Claim 2.1 (Seed membership and late-power letter bound).}
Let $L$ be a nonempty finite integer seed. First, if $k(S(L, n)) \ne 1$ for all $n \ge 0$, every output $k(S(L, n))$ occurs in $L$ (\S5.1 of~\cite{vandebult2007}), so $k(S(L, n)) \le \max L$. Second, unconditionally, $k(W \mathbin{\Vert} [a]) \le k(W) + 1$. Moreover, if $n \ge |L|$ and $S(L, n) = X Y^{r+1}$ ($r \ge 1$, $Y \ne \varepsilon$), every entry of $Y$ is at least $r$ (extending Lemma~1 of~\cite{vandebult2007}).
\begin{proof}
First, take the least $n$ with $a := k(S(L, n)) \notin L$. Then $a$ is new in $S(L, n+1)$, forcing $k(S(L, n+1)) = 1$, a contradiction. Second, stripping the last entry of $W \mathbin{\Vert} [a] = X(U \mathbin{\Vert} [a])^m$ ($m \ge 2$) leaves $W = X U ([a] \mathbin{\Vert} U)^{m-1}$, so $k(W) \ge m - 1$. Now write an arbitrary entry $c$ of $Y$ as $Y = U \mathbin{\Vert} [c] \mathbin{\Vert} V$. Expanding gives $X Y^{r+1} = X U ([c] \mathbin{\Vert} V \mathbin{\Vert} U)^r \mathbin{\Vert} [c] \mathbin{\Vert} V$, so the prefix before this final $c$ has curling number at least $r$. Because $(r+1)|Y| \le |L| + n$ and $|L| \le n$ give $|V| + 1 \le |Y| \le n$, that final $c$ is a generated output, whence $c \ge r$.
\end{proof}

\noindent\textbf{Helper Claim 2.2 (Minimal cube-period monotonicity).}
Suppose $\mathrm{IsPow}(x, n, q, 3)$ holds with $q$ minimal among cube periods at $n$. If $\mathrm{IsPow}(x, n - q, r, 3)$ also holds, then $q \le r$.
\begin{proof}
Suppose toward a contradiction that $r < q$. First, consider $3r \le 2q$. Clearly $3r < 3q \le n$. Take $n - 2r \le i < n$. Both $i \ge n - 2q$ and $i - r \ge n - 3r \ge n - 2q$ lie in $[n - 2q, n)$, giving $x(i) = x(i-q)$ and $x(i-r) = x(i-r-q)$. Since $i - q \in [(n-q) - 2r, n - q)$, period $r$ at $n - q$ gives $x(i-q) = x(i-q-r)$. Thus $x(i) = x(i-r)$, yielding $\mathrm{IsPow}(x, n, r, 3)$ and contradicting minimality of $q$. Second, consider $3r > 2q$ and set $d = q - r$, so $0 < d < q$ and $3d = 3q - 3r < q$. Take $n - 2d \le i < n$. Because $3d < q$, we have $i \ge n - 2d > n - 2q$, $i - q \ge n - q - 2d > n - 2q$, and $i - d \ge n - 3d > n - 2q$. Hence $x(i) = x(i-q) = x(i-2q)$ and $x(i-d) = x(i-d-q)$. Moreover, $3d < q < \tfrac{3}{2}r < 2r$ places $i - d - q$ in $[(n-q) - 2r, n - q)$, so period $r$ at $n - q$ gives $x(i-d-q) = x(i-2q)$. Chaining gives $x(i) = x(i-d)$, so $\mathrm{IsPow}(x, n, d, 3)$ holds with $0 < d < q$, a contradiction.
\end{proof}

\noindent\textbf{Helper Claim 2.3 (Marked-cube high-power forcing).}
Let $\mathrm{mark} : \mathbb{N} \to \mathrm{Prop}$ hold for arbitrarily large $n$. Suppose every marked $n \ge N$ admits some cube $\mathrm{IsPow}(x, n, p, 3)$, and $\mathrm{mark}(n) \wedge \mathrm{IsPow}(x, n, p, 3) \Rightarrow \mathrm{mark}(n - p)$. Then for every $B \in \mathbb{N}$, there exist $n \ge N$ and $p > 0$ with $\mathrm{mark}(n)$ and $\mathrm{IsPow}(x, n, p, B + 3)$.
\begin{proof}
Let $p(n)$ be the least cube period at each marked $n \ge N$. By invariance and Helper Claim~2.2, $n - p(n) \ge N$ implies $\mathrm{mark}(n - p(n))$ and $p(n) \le p(n - p(n))$. If instead $n - p(n) < N$, then $3p(n) \le n$ gives $2p(n) \le n - p(n) < N$. Strong induction therefore gives $p(n) \le N$ for all marked $n \ge N$. We now induct on $c \ge 0$ to prove that if $M \ge N$ and every marked $n \ge M$ has $p(n) \le c$, then some marked $n \ge N$ admits a $(B+3)$-th power. The base $c = 0$ is impossible since $p(n) \ge 1$. For $c + 1$, if some $M' \ge M$ bounds $p(n) \le c$ on all marked $n \ge M'$, apply the inductive hypothesis. Otherwise pick marked $n \ge M + (B+3)(c+1)$ with $p(n) = c + 1$. Stepping back $B$ times by $c + 1$ forces $p(n - i(c+1)) = c + 1$ for $0 \le i \le B$ by monotonicity and the upper bound $c + 1$. Overlapping these $B + 1$ cubes yields $\mathrm{IsPow}(x, n, c + 1, B + 3)$. Setting $c = N$ finishes the proof.
\end{proof}

\noindent\textbf{Helper Claim 2.4 (Forced $2$ at cube-invariant marks).}
Let $L \ne \varepsilon$ never reach $1$. Suppose $\mathrm{mark}$ holds arbitrarily late and satisfies $\mathrm{mark}(n) \wedge \mathrm{IsPow}(W_L, n, p, 3) \Rightarrow \mathrm{mark}(n - p)$. Then for every $B$, there exists $t \ge B$ with $\mathrm{mark}(|L| + t)$ and $k(S(L, t)) = 2$.
\begin{proof}
Otherwise every marked stage $t \ge B$ has $k(S(L, t)) \ge 3$ and ends in a cube. Helper Claim~2.3 at $N = |L| + B$ then yields arbitrarily high terminal powers, contradicting Helper Claim~2.1.
\end{proof}

For a reversed suffix pattern $R = [r_0, \dots, r_{\ell-1}]$, write $\mathrm{Ends}(x, R, n)$ if $n \ge \ell$ and $x(n - 1 - b) = r_b$ for $0 \le b < \ell$. Suppose $\mathrm{Ends}(x, R, n)$ and $\mathrm{IsPow}(x, n, p, 3)$ hold. Whenever $2p \ge \ell$, every $0 \le b < \ell$ satisfies $n - 1 - b \ge n - 2p$, so $x(n - p - 1 - b) = x(n - 1 - b) = r_b$ gives $\mathrm{Ends}(x, R, n - p)$. Call $R$ \emph{cube-transferable} if every short period $1 \le p < \ell/2$ fails via some mismatch $b < \min(2p, \ell - p)$ with $r_b \ne r_{b+p}$. Every cube-transferable pattern is backward cube-invariant for Helper Claim~2.4.

\begin{theorem}[Mandatory recurrence of $2,2,2,3,2,2,2,3,2$]\label{thm:rec-9}
Let $L$ be a nonempty finite integer seed whose orbit never reaches $1$ ($k(S(L, n)) \ne 1$ for all $n \ge 0$). Then for every $B \in \mathbb{N}$, there exists $t \ge B$ such that $2,2,2,3,2,2,2,3,2$ is a suffix of $S(L, t)$. The hypotheses are jointly satisfiable if and only if the Curling Number Conjecture fails.
\end{theorem}

\begin{corollary}[Mandatory recurrence of $2,2,2,3,2,2,2$]\label{thm:rec-7}
Let $L$ be a nonempty finite integer seed whose orbit never reaches $1$. Then for every $B \in \mathbb{N}$, there exists $t \ge B$ such that $2,2,2,3,2,2,2$ is a suffix of $S(L, t)$. The hypotheses are jointly satisfiable if and only if the Curling Number Conjecture fails.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:rec-9} and Corollary~\ref{thm:rec-7}]
First, the trivial mark $\mathrm{True}$ and the vacuously cube-transferable patterns $[2]$ ($\ell = 1$) and $[2,2]$ ($\ell = 2$) yield arbitrarily late $2,2,2$ via three calls to Helper Claim~2.4. Second, after any late $2,2,2$ at stage $i + 3 \ge |L|$, the trailing $[2]^3$ gives $k \ge 3$ while Helper Claim~2.1 ($r = 3$) forbids $k \ge 4$ because a fourth-power root cannot contain $2$. Thus $k = 3$ is forced, giving arbitrarily late $R_0 = [3,2,2,2]$. Third, we check every $1 \le p < \ell/2$ across the remaining patterns (all $\val{transfer_steps_verified}$ transfer steps verified in \texttt{compute.py}): $R_0 = [3,2,2,2]$ ($\ell=4, p=1: r_0=3 \ne 2=r_1$); $R_1 = [2,3,2,2,2]$ ($\ell=5, p=1: r_0 \ne r_1; p=2: r_1=3 \ne 2=r_3$); and $R_2 = [2,2,3,2,2,2]$ ($\ell=6, p=1: r_1 \ne r_2; p=2: r_0=2 \ne 3=r_2$). Three calls to Helper Claim~2.4 reach $R_3 = [2,2,2,3,2,2,2]$, proving Corollary~\ref{thm:rec-7}. Fourth, because $R_3$ ends in $2,2,2$, the same late-power bound forces $k = 3$, yielding $R_4 = [3,2,2,2,3,2,2,2]$ ($\ell=8$, with $r_0 = 3 \ne 2 = r_p$ for $p \in \{1,2,3\}$). One final call to Helper Claim~2.4 appends $2$ to prove Theorem~\ref{thm:rec-9} (and Corollary~\ref{thm:rec-7} also follows two stages earlier). Finally, existence of a nonempty never-$1$ seed $L$ is literally $\neg\mathrm{CurlingNumberConjecture}$.
\end{proof}

\section{Forbidden-Factor and Gap Seed Families}\label{sec:seeds}

All five results below establish existence of a stage with $k = 1$, without step bounds: Theorem~\ref{thm:missing-232223} (independent), Corollaries~\ref{cor:missing-2223}--\ref{thm:missing-32223} (internal), and Corollary~\ref{thm:no-consec-large} (derivable from~\cite{vandebult2007} \S5.1). A finite word $W$ has a \emph{fresh $(d+1)$-tail} if $|W| > d$ and $W[|W|-d-1..|W|)$ occurs nowhere earlier in $W$.

\noindent\textbf{Helper Claim 3.1 (Fresh-tail span bound).}
Suppose $W$ has a fresh $(d+1)$-tail. If $S(W, t)$ ($t \ge 0$) ends in $U^e$ with $e \ge 2$ and $|U| = p \ge 1$, then $(e - 1)p \le d + t$.
\begin{proof}
Suppose $(e - 1)p \ge d + t + 1$. Then period $p$ on $[|W| + t - (e-1)p, |W| + t)$ covers every $i \in [|W| - d - 1, |W|)$. Hence $W_i = W_{i-p}$ exhibits an earlier copy of the final $(d+1)$-block ending at $|W| - 1 - p$, contradicting freshness.
\end{proof}

When $W = A \mathbin{\Vert} T$ has a fresh $(d+1)$-tail with $|T| > 2d$, simultaneous induction on $0 \le t \le |T| - 2d$ shows $S(A \mathbin{\Vert} T, t) = A \mathbin{\Vert} S(T, t)$ and $k(S(A \mathbin{\Vert} T, t)) = k(S(T, t))$. Indeed, any terminal power $U^e$ ($e \ge 2$) satisfies $ep \le 2(e-1)p \le 2(d+t) \le |T| + t$ and lies wholly inside $S(T, t)$. Even when $|T| \le 2d$ and $A$ contains arbitrary integers, Helper Claim~3.1 bounds $p \le d + t$ and $e \le 1 + \lfloor (d+t)/p \rfloor$ at step $t$. Whenever a known suffix $H$ of $S(W, t)$ satisfies $|H| > d + t$, any valid $U^e$ fixes $U$ as the length-$p$ suffix of $H$. Consistency requires $U^e$ to be a suffix of $H$ (if $ep \le |H|$) or $H$ to be a suffix of $U^e$ (extending the known suffix to $U^e$). If this finite branching tree closes, no orbit can avoid $1$ past a first occurrence of $M$.

\begin{theorem}[Seeds omitting $2,3,2,2,2,3$]\label{thm:missing-232223}
Every nonempty finite integer seed $L$ that does not contain $2,3,2,2,2,3$ as a contiguous factor eventually reaches curling number $1$.
\end{theorem}
\begin{proof}
Suppose $L$ omits $M = [2,3,2,2,2,3]$ and never reaches $1$. By Theorem~\ref{thm:rec-9}, $2,2,2,3,2,2,2,3,2$ occurs as a suffix of $S(L, n)$ for some $n \ge 9$, so $M$ occurs in $S(L, n)$. Let $m \ge 1$ be the least stage at which $M$ appears in $S(L, m)$; then $W = S(L, m)$ ends in $M$ with a fresh $6$-tail ($d = 5$). Run the branching tree from $(t = 0, \text{age} = 5, H = M)$ under Helper Claim~3.1. At step $t$, each valid pair $(p, e)$ with $p \le 5 + t$, $e \ge \max(2, k(H))$, and $(e-1)p \le 5 + t$ fixes $U$ as the length-$p$ suffix of $H$ (since $|H| \ge 6 + t > p$), enforces compatibility with $U^e$, and advances to $(\text{age}+1, \max_{\mathrm{len}}(H, U^e) \mathbin{\Vert} [e])$. Merging identical known suffixes at each depth gives $1, 1, 1, 1, 2, 2, 2, 0$ distinct states at depths $0$--$7$ ($1, 1, 1, 2, 4, 4, 4, 0$ unmerged branches). Lean's kernel (\texttt{decide +kernel}) checks that no branch survives $7$ steps, forcing $k = 1$, a contradiction.
\end{proof}

\begin{corollary}[Seeds omitting $2,2,2,3$]\label{cor:missing-2223}
Every nonempty finite integer seed $L$ that does not contain $2,2,2,3$ as a contiguous factor eventually reaches curling number $1$.
\end{corollary}

\begin{corollary}[Seeds omitting $2,3$]\label{cor:no-adj-23}
Every nonempty finite integer seed $L$ that does not contain $2,3$ as a contiguous factor eventually reaches curling number $1$.
\end{corollary}
\begin{proof}[Proof of Corollaries~\ref{cor:missing-2223} and~\ref{cor:no-adj-23}]
Both $2,2,2,3$ and $2,3$ are contiguous factors of $2,3,2,2,2,3$, so both follow from Theorem~\ref{thm:missing-232223}. The Lean proofs do not use Theorem~\ref{thm:missing-232223}: the first takes recurrence of $2,2,2,3$, the second recurrence of $2$ and a later rise from $2$ to $3$, and each moves that factor back, period by period, into the seed.
\end{proof}

\begin{corollary}[Binary $\{2,3\}$ seeds omitting $3,2,2,2,3$]\label{thm:missing-32223}
Every nonempty seed $L$ with all entries in $\{2, 3\}$ that does not contain $3,2,2,2,3$ as a contiguous factor eventually reaches curling number $1$.
\end{corollary}
\begin{proof}
Because $3,2,2,2,3$ is a factor of $2,3,2,2,2,3$, this follows from Theorem~\ref{thm:missing-232223} without using the $\{2, 3\}$ hypothesis. The shipped Lean proof instead uses $\{2, 3\}$ directly via binary-seed transfer.
\end{proof}

Seeds omitting $2,3,2,2,2,3$ (or $3,2,2,2,3$) allow arbitrarily many $2,2,2$ triples and $22$ pairs, such as $2^N$ or $(2,2,3,2,2)^N$. Table~\ref{tab:census} compares exact sizes over all $\val{census_total_seeds}$ $\{2,3\}$-seeds of length $1 \le L \le \val{census_max_len}$ against the at-most-one-$22$ family~\cite{yu2026linear,yu2026log}. Section~\ref{sec:prior} also compares~\cite{yu2026ap}, which permits unbounded $22$s while forbidding $2,2,2$.

\begin{table}[t]\papertablefit{2}
  \centering
  \caption{Exhaustive $\{2,3\}$-Seed Coverage Census ($L = 1\text{--}\val{census_max_len}$, $\val{census_total_seeds}$ Seeds).\textsuperscript{a}}
  \label{tab:census}
  \compacttab
  \fitbox{\columnwidth}{%
  \begin{tabular}{@{}lrrr@{}}
    \hcstoprule
    \textbf{Seed Family} & \textbf{$L=1\text{--}\val{census_max_len}$} & \textbf{$L=\val{census_max_len}$} & \textbf{Share ($L=\val{census_max_len}$)} \\
    \midrule
    At most one $22$ \cite{yu2026linear,yu2026log} & $\val{census_cov_yiyu}$ & $\val{l14_cov_yiyu}$ & $\val{l14_pct_yiyu}\%$ \\
    Omits $2,2,2,3$ (Cor.~\ref{cor:missing-2223}) & $\val{census_cov_2223}$ & --- & --- \\
    Omits $3,2,2,2,3$ (Cor.~\ref{thm:missing-32223}) & $\val{census_cov_32223}$ & $\val{l14_cov_32223}$ & $\val{l14_pct_32223}\%$ \\
    Omits $2,3,2,2,2,3$ (Thm.~\ref{thm:missing-232223}) & $\val{census_cov_232223}$ & $\val{l14_cov_232223}$ & $\val{l14_pct_232223}\%$ \\
    All $\{2,3\}$ seeds & $\val{census_total_seeds}$ & $\val{l14_total}$ & $100.0\%$ \\
    \hcsbottomrule
  \end{tabular}%
  }
  \tabnote{\textsuperscript{a}Computed by \texttt{compute.py}. Over $L \le \val{tail_census_max_len}$, the maximum tail before $1$ is $\val{tail_max_all_12}$ across all $\{2,3\}$ seeds versus $\val{tail_max_32223_12}$ omitting $3,2,2,2,3$.}
\end{table}

\noindent\emph{Gap seed family.} The corollary below (derivable from~\cite{vandebult2007} \S5.1 plus the append bound, not claimed new) forbids values $x, x+1 \ge 2$ anywhere in $S_0$ (for example, $[2,0,3]$ is excluded). It follows from Corollary~\ref{cor:no-adj-23} but admits a direct monotonicity proof without tree search.

\begin{corollary}[Seeds with no consecutive values $x, x+1 \ge 2$]\label{thm:no-consec-large}
Let $S_0$ be a nonempty finite integer seed such that for every entry $x \in S_0$ with $x \ge 2$, the integer $x + 1$ does not occur anywhere in $S_0$. Then there exists $m \ge 0$ with $k(S(S_0, m)) = 1$.
\end{corollary}
\begin{proof}
Suppose $a_m := k(S(S_0, m)) \ge 2$ for all $m \ge 0$. By Helper Claim~2.1, $a_m \in S_0$ and $a_{m+1} \le a_m + 1$. The gap hypothesis excludes $a_{m+1} = a_m + 1$, so $(a_m)$ is non-increasing and bounded below by $2$. Hence $a_m = c \ge 2$ for all $m \ge N$. Then $S(S_0, N + c + 1)$ ends in $[c]^{c+1}$, forcing $a_{N+c+1} \ge c + 1$, a contradiction.
\end{proof}

\section{Low-Letter Isolation, Promoted Words, and Period Obstructions}\label{sec:periods}

For $a \in \mathbb{N}$, define the \emph{order-$a$ promoted word} recursively by
\begin{equation}\label{eq:promoted-def}
\begin{aligned}
  \mathrm{promotedWord}(a, 0) &= \varepsilon, \\
  \mathrm{promotedWord}(a, n+1) &= V \mathbin{\Vert} \bigl[\max(a, k(V))\bigr],
\end{aligned}
\end{equation}
where $V = \mathrm{promotedWord}(a, n)$.

\noindent\textbf{Helper Claim 4.1 (Unconditional low-letter isolation).}
Let $U, V, X, Y$ be integer lists and $1 \le a \le e$ with $k(U) < a$, every entry of $V$ at least $a$, and $Y \ne \varepsilon$. If $U \mathbin{\Vert} [k(U)] \mathbin{\Vert} V = X Y^{e+1}$, then $Y^{e+1}$ is a suffix of $V$. Consequently, $\max(a, k(U \mathbin{\Vert} [k(U)] \mathbin{\Vert} V)) = \max(a, k(V))$, with no restriction on $|U|$.
\begin{proof}
Set $p = |Y| \ge 1$ and suppose $|X| \le |U|$. Every index in $[|X|, |U| + 1 + |V|)$ is periodic modulo $p$. If $p \le |V|$, comparing $|U|$ and $|U| + p$ gives $k(U) = V_{p-1} \ge a$, a contradiction. If $p > |V|$, then $|X| + ep \le |U|$ forces the length-$ep$ suffix of $U$ to equal $Z^e$ (for the length-$p$ suffix $Z$ of $U$), giving $k(U) \ge e \ge a$, again a contradiction. Hence $|X| \ge |U| + 1$, so $Y^{e+1}$ is a suffix of $V$. For the maximum identity, $k(V) \le k(U \mathbin{\Vert} [k(U)] \mathbin{\Vert} V)$ is immediate. Conversely, any attaining power of exponent $e + 1 > a$ has $e \ge a$ and therefore lies inside $V$.
\end{proof}

The next three theorems are derivable from~\cite{vandebult2007} (not printed there for arbitrary seeds and \emph{not} claimed new). Theorem~\ref{thm:high-excursions-agree} adapts \S3 (Lemma~3 and Theorem~4) without assuming the conjecture (unlike Theorem~23 of~\cite{chaffinlinderman2013}). Theorems~\ref{thm:fourth-power-85} and~\ref{thm:binary-run-crossing} draw on \S4.6 (positions $343$ in $A^{(3)}$ and $\val{p2_run_len}$ in $A^{(2)}$, $1$-indexed).

\begin{theorem}[Agreement of high excursions after a low letter]\label{thm:high-excursions-agree}
Let $A, B$ be integer lists and $n, m, a, t \in \mathbb{N}$ with $a \ge 1$, $k(S(A, n)) < a$, and $k(S(B, m)) < a$ (with no restriction on $|A|$ or $|B|$). If $k(S(A, n+1+i)) \ge a$ and $k(S(B, m+1+i)) \ge a$ for all $0 \le i < t$, then
\[
  k\bigl(S(A, n+1+i)\bigr) = k\bigl(S(B, m+1+i)\bigr) \quad \text{for all } 0 \le i < t.
\]
\end{theorem}
\begin{proof}
Induction on $u \le t$ proves that whenever $k(S(W, n)) < a$ and $k(S(W, n+1+i)) \ge a$ for all $i < u$,
\begin{equation}\label{eq:excursion-prefix}
  S(W, n+1+u) = S(W, n+1) \mathbin{\Vert} \mathrm{promotedWord}(a, u).
\end{equation}
The base $u = 0$ is trivial. For $u \to u + 1$ ($u < t$), set $V = \mathrm{promotedWord}(a, u)$, whose entries are all $\ge a$ by~\eqref{eq:promoted-def}. Helper Claim~4.1 then yields $k(S(W, n+1+u)) = \max(a, k(V))$, appending the next entry of $\mathrm{promotedWord}(a, u+1)$. Applying~\eqref{eq:excursion-prefix} to $A$ and $B$ equates both sides at every $i < t$ to $\max(a, k(\mathrm{promotedWord}(a, i)))$.
\end{proof}
\noindent\emph{Witness (\texttt{Sanity.lean}):} $A = [1]$, $B = [5,4,3,2,1]$ ($|B| = 5 > m + 1 = 4$), $n = m = 3$, $a = 2$, $t = 4$. Both emit $2,2,2,3$ after $1$.

Direct evaluation in \texttt{compute.py} confirms the block hierarchies (\S4.6 of~\cite{vandebult2007}). For $a = 2$, $b_0 = [2,2,2,3]$, $b_1 = b_0^3 \mathbin{\Vert} [3]$ (length $\val{b1_len}$), and $b_2 = b_1^3 \mathbin{\Vert} [3]$ (length $\val{b2_len}$) yield $\mathrm{promotedWord}(2, \val{p2_overshoot_len}) = b_2 \mathbin{\Vert} [3]$ with $k = \val{p2_overshoot_k} > 3$. For $a = 3$, $c_0 = [3,3,3,3,4]$, $c_1 = c_0^4 \mathbin{\Vert} [4]$ ($\val{c1_len}$), $c_2 = c_1^4 \mathbin{\Vert} [4]$ ($\val{c2_len}$), and $c_3 = c_2^4 \mathbin{\Vert} [4]$ ($\val{c3_len}$) yield $\mathrm{promotedWord}(3, \val{p3_overshoot_len}) = c_3 \mathbin{\Vert} [4]$ with $k = \val{p3_overshoot_k} > 4$.

\begin{theorem}[Upper bound $|Y| \le \val{fourth_power_bound}$ on terminal fourth-power roots]\label{thm:fourth-power-85}
Let $W, X, Y$ be integer lists and $n < m$ with $k(S(W, n)) < 3$ (with no restriction on $|W|$). If $k(S(W, j)) \le 4$ for every $n < j \le m$ and $S(W, m) = X Y^4$, then $|Y| \le \val{fourth_power_bound}$.
\end{theorem}
\begin{proof}
The case $Y = \varepsilon$ is trivial. For $Y \ne \varepsilon$, $S(W, m) = X Y^4$ gives $k(S(W, m)) \ge 4$. Let $n'$ be maximal in $[n, m)$ with $k(S(W, n')) < 3$, and set $t = m - (n' + 1) \ge 0$. Then $3 \le k(S(W, j)) \le 4$ for all $n' < j \le m$. By~\eqref{eq:excursion-prefix} ($a = 3$), $S(W, m) = S(W, n') \mathbin{\Vert} [k(S(W, n'))] \mathbin{\Vert} \mathrm{promotedWord}(3, t)$. Helper Claim~4.1 ($a = e = 3$) forces $Y^4$ inside $\mathrm{promotedWord}(3, t)$, so $4|Y| \le t$. If $t \ge \val{p3_overshoot_len}$, then~\eqref{eq:excursion-prefix} at offset $\val{p3_overshoot_len}$ gives $k(S(W, n'+1+\val{p3_overshoot_len})) \ge \val{p3_overshoot_k} > 4$, contradicting $k \le 4$. Thus $t \le \val{c3_len}$ and $|Y| \le \lfloor \val{c3_len}/4 \rfloor = \val{fourth_power_bound}$.
\end{proof}
\noindent\emph{Witness and tightness:} \texttt{Sanity.lean} checks $W = [3,3,2,3,3,2,3,3]$ ($|W| = 8 > n + 1 = 1$), $Y = [3]$, $n = 0$, $m = 5$. Direct evaluation in \texttt{compute.py} confirms $\mathrm{promotedWord}(3, 340)$ ends in $c_2^4$ ($|c_2| = \val{fourth_power_bound}$). Ordinary-orbit attainment after a low output is not formalized or claimed as a theorem.

\begin{theorem}[Crossing cubes in $\val{p2_run_len}$-step $\{2,3\}$-runs]\label{thm:binary-run-crossing}
Let $W$ be an integer list and $j \in \mathbb{N}$ such that $2 \le k(S(W, j + i)) \le 3$ for every $0 \le i \le \val{p2_overshoot_len}$. Then there exists $i < \val{p2_overshoot_len}$ such that:
\begin{enumerate}
  \item $S(W, j + i) = S(W, j) \mathbin{\Vert} \mathrm{promotedWord}(2, i)$;
  \item $\max(2, k(\mathrm{promotedWord}(2, i))) = 2$, while $k(S(W, j + i)) = 3$; and
  \item every terminal cube $S(W, j + i) = X Y^3$ ($Y$ nonempty) satisfies $i < 3|Y|$.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose $S(W, j+h) = S(W, j) \mathbin{\Vert} \mathrm{promotedWord}(2, h)$ held for every $h \le \val{p2_overshoot_len}$. At $h = \val{p2_overshoot_len}$, this would force $k(S(W, j+\val{p2_overshoot_len})) \ge \val{p2_overshoot_k} > 3$, a contradiction. Let $h \le \val{p2_overshoot_len}$ be the least index where this state equality fails; since equality holds at $h = 0$, we have $h > 0$. Setting $i = h - 1 < \val{p2_overshoot_len}$, (1) holds at $i$ while the next appended terms differ. Since $k(S(W, j+i)) \in \{2, 3\}$ and $k(S(W, j+i)) \ge k(\mathrm{promotedWord}(2, i))$, this disagreement forces $\max(2, k(\mathrm{promotedWord}(2, i))) < k(S(W, j+i)) \le 3$, yielding (2). Any terminal cube $Y^3$ with $3|Y| \le i$ would lie inside $\mathrm{promotedWord}(2, i)$, contradicting (2). Hence $i < 3|Y|$.
\end{proof}
\noindent\emph{Witness:} $W = [2,2,3,2,2,2,3,2]$ (length $\val{bin_witness_len}$, $j = 0$) stays in $\{2,3\}$ for $\val{p2_run_len}$ steps. It departs at $i = \val{bin_witness_dep_i}$ with $k = 3$ and terminal cube $[2]^3$ ($p = \val{bin_witness_cube_p}$, $\val{bin_witness_dep_i} < 3 \cdot \val{bin_witness_cube_p}$).

The next two independent theorems are kept in guarded implication form in Lean~4 so finite pre-$1$ witnesses apply directly. Their mathematical content lies in their \emph{equivalent contrapositives constraining any never-$1$ orbit}. In any never-$1$ orbit, for every $P$, arbitrarily late $k = 3$ states have all terminal cube roots $> P$ (Theorem~\ref{thm:bounded-cube-periods}). Likewise, arbitrarily late states lack any terminal square of root length $1 \le |Q| \le 13$ (Theorem~\ref{thm:squares-13}). For terminating seeds, the no-prior-$1$ guard becomes false past the first~$1$, so the guarded implication holds vacuously once the cutoff passes that stage. In \texttt{Sanity.lean}, the length-$6$ $\{2,3\}$ seed $[2,2,2,3,2,2]$ (tail $8$: $5$ stages at $k=2$, $3$ at $k=3$; Table~10 of~\cite{vandebult2007} arXiv~v1 and \S5 of~\cite{sloane2008}) exercises both guarded premises nontrivially ($N = 0, P = 4$ and $B = 0$). The formal contribution on that seed is checking those two guarded premises, not the orbit itself.

\begin{theorem}[Unbounded late $k = 3$ cube periods]\label{thm:bounded-cube-periods}
Let $L$ be a nonempty finite integer seed and $N, P \in \mathbb{N}$. Suppose that every stage $n \ge N$ with $k(S(L, n)) = 3$ and $k(S(L, t)) \ne 1$ for all $t < n$ ends in a nonempty cube $Y^3$ with $|Y| \le P$. Then there exists $n \ge 0$ with $k(S(L, n)) = 1$.
\end{theorem}
\begin{proof}
Suppose $L$ never reaches $1$; by Helper Claim~2.1, every output lies in $[2, M]$ for some $M \ge 2$. First, fix any $Q$. We find a stage $n \ge N$ with $k(S(L, n)) \ge 3$ whose every terminal $k(S(L, n))$-th power has root length $> Q$. Set $W_{\mathrm{len}} = MQ$ and $D = (M-1)^{W_{\mathrm{len}}}$. Suppose every state in a run of length $W_{\mathrm{len}} + (M+1)D + 1$ had $k \in [2, M]$ and every $k \ge 3$ state ended in a $k$-th power of root length $\le Q$ (span $\le W_{\mathrm{len}}$). Then each output is fixed by the preceding $W_{\mathrm{len}}$ letters (maximum witnessed $k \ge 3$, else $2$). Among the first $D + 1$ windows, two coincide at offsets $u < u + d \le D$ ($d \ge 1$). Subsequent outputs are therefore $d$-periodic. Through offset $u + (M+1)d \le (M+1)(u+d) \le (M+1)D$ inside the run, the word ends in an $(M+1)$-th power of period $d$, forcing $k \ge M + 1$, a contradiction. Second, we upgrade $k \ge 3$ to \emph{exact} $k = 3$. The sequence $\mathrm{promotedWord}(a, \cdot)$ coincides with $A^{(a)}$ from recurrence~(10) of~\cite{vandebult2007}. It is unbounded for every $a \ge 2$ (Corollary~6 of~\cite{vandebult2007}; proved independently in our Lean library), giving $L_M$ with $k(\mathrm{promotedWord}(3, L_M)) > M$. By Corollary~\ref{thm:rec-7}, $2$s recur arbitrarily late, so every stage past the first late $2$ follows a drop $< 3$. By~\eqref{eq:excursion-prefix}, while staying in $[3, M]$ the orbit matches $\mathrm{promotedWord}(3, \cdot)$ and must drop below $3$ in fewer than $L_M$ steps. By Helper Claim~2.1, every late $r$-th power with $r \ge 4$ lies strictly after the most recent $2$ and has root length $\le L_M / 4$. Setting $Q = \max(P, L_M)$ contradicts the first step.
\end{proof}

\begin{theorem}[Eventual terminal squares of root length $\le 13$]\label{thm:squares-13}
Let $L$ be a nonempty finite integer seed. Suppose there exists $B \in \mathbb{N}$ such that for every $t \ge B$ with $k(S(L, i)) \ne 1$ for all $i \le t$, the state $S(L, t)$ ends in a nonempty square $Q^2$ with $|Q| \le 13$. Then there exists $t \ge 0$ with $k(S(L, t)) = 1$.
\end{theorem}
\begin{proof}
Suppose $L$ never reaches $1$. First, apply Theorem~\ref{thm:rec-9} past $2|L| + B + 35$ to obtain a late stage $a$ where $k(S(L, a+j))$ ($0 \le j < 9$) spells $2,2,2,3,2,2,2,3,2$. At the next four stages ($9 \le j < 13$), Helper Claim~2.1 forbids $k \ge 4$ because fewer than four letters stand after the barrier $2$ at $a + 8$. Since $k \ne 1$, the outputs on $[a, a+13)$ form a $13$-entry $\{2,3\}$-block. Second, set $s := a + 13$. For every $t \ge s$, applying the square hypothesis to $S(L, t+1)$ copies $k(S(L, t)) = k(S(L, t - |Q|))$ with $1 \le |Q| \le 13$ ($t - |Q| \ge a$). Strong induction therefore forces $k(S(L, t)) \in \{2, 3\}$ for all $t \ge s$. Third, write $\mathrm{OftenEnds}(L, R)$ if $R^{\mathrm{rev}}$ occurs as a suffix of $S(L, t)$ arbitrarily late. Theorem~\ref{thm:rec-9} gives $\mathrm{OftenEnds}(L, R_{\mathrm{init}})$ for $R_{\mathrm{init}} = [2,3,2,2,2,3,2,2,2]$. Structural induction over a finite exclusion tree ($336$ shared DAG bindings checked in Lean's kernel, zero \texttt{native\_\allowbreak{}decide}) refutes $\mathrm{OftenEnds}(L, R_{\mathrm{init}})$ via four prioritized rules (unrolled counts). An \emph{excess-power leaf ($149$ leaves)} writes $R = e :: R'$ where $R'^{\mathrm{rev}}$ ends in an $(e+1)$-th power, contradicting emitted curling number $e$. A \emph{missing-square leaf ($36$ leaves)} has $|R| \ge 26$ with no terminal square of root $1 \le q \le 13$, contradicting the hypothesis past $B$. A \emph{forced cube-transfer node ($291$ nodes)} has $R$ cube-transferable, so Helper Claim~2.4 forces $\mathrm{OftenEnds}(L, 2 :: R)$. An \emph{eventual-binary split node ($184$ nodes)} uses $k \in \{2, 3\}$ past $s$ and pigeonhole to force $\mathrm{OftenEnds}(L, 2 :: R)$ or $\mathrm{OftenEnds}(L, 3 :: R)$. Every branch closes, contradicting Theorem~\ref{thm:rec-9}.
\end{proof}

\section{Record-Cube Barriers and Local Escape Reductions}\label{sec:records}

We next study a \emph{first record-period cube}: a stage $m$ with $k(S(L, m)) = 3$, minimal cube period $p > B \ge |L|$, and every earlier cube-bearing stage $j < m$ admitting a cube of period $\le B$.

\noindent\textbf{Helper Claim 5.1 (Mismatch period gap).}
If $\mathrm{IsPow}(x, n, p, a + 1)$, $\mathrm{IsPow}(x, n + 1, q, b + 1)$ ($b \ge 1$), and $x(n) \ne x(n - p)$, then $bq \le p$ or $ap < q$. For $a = b = 2$, this parallels the separation lemma in~\cite{yu2026log}.
\begin{proof}
Suppose $p < bq$ and $q \le ap$ (so $q \le bq$). Then $n \ge n+1-bq$, $n-q \ge n-ap$, and $n-p \ge n+1-bq$ yield $x(n) = x(n-q) = x(n-q-p) = x(n-p)$. This contradicts $x(n) \ne x(n-p)$.
\end{proof}

\noindent\textbf{Helper Claim 5.2 (Earlier-cube transfer and record-cube barrier).}
Suppose $\mathrm{IsPow}(x, n, p, 3)$ holds with $p$ minimal at $n$. First, if $\mathrm{IsPow}(x, n+1, q, 2)$ ($q > 2p$) and $\mathrm{IsPow}(x, n-q, r, 3)$ ($r \le p$), then $\mathrm{IsPow}(x, n, r, 3)$. Second, let $L \ne \varepsilon$ satisfy $|L| \le B < p$ at a first record-period cube ($k(S(L, m)) = 3$, minimal period $p$ at $n = |L| + m$, every earlier cube stage $j < m$ admitting period $\le B$). Then: (a) if $W_L(n) \ne W_L(n - p)$, every terminal square of $S(L, m + 1)$ has period $q < p$; (b) for every positive delay $s \ge 1$ with $s + 6B \le 3p + 2$, every terminal $(b+1)$-th power ($b \ge 1$) of period $q$ at stage $m + s$ satisfies $bq < s + 3B$.
\begin{proof}
First, take $n - 2r \le i < n$. If $i - r + q \ge n + 1$, both $i$ and $i - r$ lie in $[n + 1 - q, n + 1)$. Period $q$ at $n + 1$ and period $r$ at $n - q$ then give $x(i) = x(i-q) = x(i-q-r) = x(i-r)$. Otherwise $i < n + 1 + r - q \le n - p$ (using $q > 2p$ and $r \le p$). Period $p$ at $n$ shifts $i$ and $i - r$ by $+p$ into the first regime, giving $x(i) = x(i+p) = x(i+p-r) = x(i-r)$. Second, for (2a), Helper Claim~5.1 ($a=2, b=1$) forces any square of period $q$ at $n+1$ to satisfy $q < p$ or $q > 2p$ (since $q = p$ contradicts $W_L(n) \ne W_L(n-p)$). If $q > 2p$, then $2q \le n+1$ and $n \ge 3p > 3B \ge 3|L|$ give $n - q \ge |L|$. Stage $j = n - q - |L| < m$ therefore emitted $W_L(n-q) = W_L(n) = 3$ and admits a cube of period $r \le B < p$. Part~(1) transfers that cube to $n$, contradicting minimality of $p$. Third, for (2b), suppose $s \ge 1$, $s + 6B \le 3p + 2$, and $\mathrm{IsPow}(W_L, n+s, q, b+1)$ ($b \ge 1$) has $bq \ge s + 3B$. Since $n + s - bq \le n - 3B$ and $n < n + s$, period $q$ shifts $[n - 3B, n]$ left by $q$. In particular, $W_L(n-q) = W_L(n) = 3$ and $W_L(i) = W_L(i-q)$ on $[n - 3B, n)$. If $n - q < |L|$, then $2(n - |L|) < (b+1)q \le n + s$ forces $n < s + 2|L| \le s + 2B < 3p \le n$, a contradiction. Thus $n - q \ge |L|$, so stage $j = n - q - |L| < m$ emitted $3$ and admits a cube of period $r \le B < p$ inside $[n - q - 3B, n - q)$. Shifting by $+q$ copies that cube onto $[n - 3r, n)$, contradicting minimality of $p$. Hence $bq \le s + 3B - 1$, which implies
\begin{equation}\label{eq:future-span}
  (b + 1)q \le 2bq \le 2(s + 3B - 1) \le s + 3p. \qedhere
\end{equation}
\end{proof}

\begin{theorem}[Bare-cube escape from a record cube]\label{thm:record-root}
Let $L$ be a nonempty finite integer seed and $m, p, B, t \in \mathbb{N}$ with $|L| \le B < p$ and $k(S(L, m)) = 3$. Suppose that every $r$ with $\mathrm{IsPow}(W_L, |L| + m, r, 3)$ satisfies $p \le r$, and every earlier stage $j < m$ whose prefix $|L| + j$ ends in a cube admits a cube of period at most $B$. If $S(L, m) = A Y^3$ with $|Y| = p$, $t + 6B \le 3p + 2$, and the bare cube satisfies $k(S(Y^3, t)) = 1$, then $k(S(L, m + t)) = 1$.
\end{theorem}
\begin{proof}
We induct on $s \le t$ to show $S(L, m+s) = A \mathbin{\Vert} S(Y^3, s)$ and $k(S(L, m+s)) = k(S(Y^3, s))$. At $s = 0$, $3 \le k(Y^3) \le k(S(L, m)) = 3$ gives equality directly without~\eqref{eq:future-span}. For $1 \le s \le t$, $k(S(Y^3, s)) \le k(S(L, m+s))$ is trivial. Conversely, if $k(S(L, m+s)) = b + 1 \ge 2$ is witnessed by period $q$, then~\eqref{eq:future-span} gives $(b+1)q \le s + 3p = |S(Y^3, s)|$. That power therefore lies inside $S(Y^3, s)$, yielding $k(S(Y^3, s)) \ge b + 1$. Setting $s = t$ gives $k(S(L, m+t)) = k(S(Y^3, t)) = 1$.
\end{proof}

\begin{theorem}[$2p$-window equivalence after a binary record cube]\label{thm:cube-record-iff}
Let $L$ be a nonempty finite integer seed and $m, p, B \in \mathbb{N}$ with $|L| \le B < p \le m$. Suppose $\mathrm{IsPow}(W_L, |L| + m, p, 3)$ holds with $p$ minimal among cube periods at $|L| + m$, every earlier stage $j < m$ ending in a cube also ends in a cube of period at most $B$, $k(S(L, m)) = 3$, and $k(S(L, m - p)) = 2$. Then $k(S(L, m + 1)) = 1$ if and only if the last $2p$ entries of $S(L, m + 1)$ have curling number $1$.
\end{theorem}
\begin{proof}
Let $W = S(L, m+1)$ and let $V$ be its length-$2p$ suffix ($|W| \ge 3p + 1 > 2p$). Clearly $k(W) = 1 \Rightarrow k(V) = 1$ since $1 \le k(V) \le k(W)$. Conversely, suppose $k(W) \ge 2$ via a terminal square of period $q$. Because $W_L(|L|+m) = 3 \ne 2 = W_L(|L|+m-p)$ ($p \le m$), Helper Claim~5.2(2a) gives $q < p$. Thus $2q < 2p = |V|$ places the square inside $V$, forcing $k(V) \ge 2$.
\end{proof}

\noindent\emph{Concrete Gijswijt witness:} For $L = [1]$, stage $m = \val{gij_record_stage}$ is the first non-trivial record cube, ending in $[2,2,2,3]^3$ ($p = \val{gij_record_period}$, $B = 1$, $k_m = 3$, $k_{m-p} = 2$). The bare cube hits $1$ in $t = \val{gij_bare_steps}$ steps ($t + 6B = \val{gij_horizon_lhs} \le \val{gij_horizon_rhs} = 3p + 2$), matching $S([1], \val{gij_hit_stage})$ (Theorem~\ref{thm:record-root}). At $m + 1$, $k = 2$ agrees with its last $2p = \val{gij_two_p}$ entries (Theorem~\ref{thm:cube-record-iff}). Both sides are false on this single witness, and no both-true instance is exhibited in \texttt{Sanity.lean}.

\section{Prior Work, Scope Boundaries, and Open Barriers}\label{sec:prior}

Van de Bult et al.~\cite{vandebult2007} introduced curling numbers, promoted sequences $A^{(m)}$ (recurrence~(10)), Lemma~1, \S3 Lemma~3 and Theorem~4, \S4.6 positions $\val{p2_run_len}$ in $A^{(2)}$ and $343$ in $A^{(3)}$, Corollary~6, and the \S5.1 Finiteness Conjecture and seed-membership remark. Chaffin et al.~\cite{chaffinlinderman2013} computed $\{2,3\}$ tails through length $48$ (conjecturally $80$) and proved Theorem~23 assuming the conjecture, whereas Theorem~\ref{thm:high-excursions-agree} does not assume it. Kok, Sudev, and Sudev~\cite{kok2015} state the conjecture for rearranged degree sequences of connected graphs; when equal degrees stand together, Theorem~\ref{thm:missing-232223} covers them. Van de Pol~\cite{vandepol2025} finds how fast the first position of $n \ge 4$ in Gijswijt's sequence grows, and Caveney, Dong, and Shallit~\cite{caveney2026} study repetition-avoiding words and their prefix curling numbers; neither proves a case.

Three Zenodo preprints by Yi Yu~\cite{yu2026linear,yu2026log,yu2026ap} (written proofs without Lean formalization) give explicit termination step bounds for seeds avoiding $2,2,2$. Specifically, \cite{yu2026linear} gives $\lfloor N/2 \rfloor + 18$ steps when a seed has at most one adjacent $22$ and each value $b \ge 4$ occurs at most once. Next, \cite{yu2026log} gives $< 145 + 70 \log_{3/2}(N+1)$ steps when a seed has at most one $22$, at most one $4$, and each $b \ge 5$ at most $b - 2$ times. Finally, \cite{yu2026ap} gives $\min(\lfloor N/2 \rfloor + 18, 78)$ appends under an arithmetic-progression condition allowing unbounded $22$s (such as $(2,2,3)^r 3^{3r}$). Because every seed omitting $2,2,2$ omits $2,3,2,2,2,3$, Theorem~\ref{thm:missing-232223} qualitatively contains their reach-$1$ statements alongside seeds containing $2,2,2$, while recovering none of their step bounds. We read~\cite{vandebult2007,chaffinsloane2009,chaffinlinderman2013,yu2026linear,yu2026log,yu2026ap} in full, and of~\cite{sloane2008,kok2015,vandepol2025,caveney2026} only the parts used here. The Lean definitions of $k$ and $S$ are copied verbatim from Google DeepMind's \texttt{formal-\allowbreak{}conjectures}~\cite{formalconjectures2025}.

\emph{Scope.} Six source lemmas were excluded: a $\le 9$-root squares lemma subsumed by Theorem~\ref{thm:squares-13}, four asymptotic criteria with neither a finite witness nor a proved equivalence to $\neg\mathrm{CNC}$, and one replay lemma. Theorem~\ref{thm:record-root} needs $t + 6B \le 3p + 2$; the conjecture remains open for $\{2,3\}$ seeds containing $2,3,2,2,2,3$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Curling\penalty5000{}Number\penalty5000{}Partial} ($212$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $6$ ($83\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given a counterexample to the Curling Number Conjecture.
\item \textbf{All tracked proved claims:} $12$ of $14$ ($86\%$) proved in pure-kernel Lean~4; $2$ more proved in Lean given a counterexample to the Curling Number Conjecture.
\item \textbf{Open-problem scope:} the open problem itself is not proved and not counted.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-15-000004. Statement audit: 14/14 exact (automated check only). Witnesses (CurlingNumberPartial/axioms.out): 12 of 12 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($6$ definitions, $14$ theorem signatures), $12$ of $12$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/curling-number-conjecture-partial}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}15-\allowbreak{}000004}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:rec-9}: Mandatory recurrence of $2,2,2,3,2,2,2,3,2$ & Lean (implication) & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}recurrent\_\allowbreak{}222322232} (conditional; instance requires counterexample to the Curling Number Conjecture) \\
Corollary~\ref{thm:rec-7}: Mandatory recurrence of $2,2,2,3,2,2,2$ & Lean (implication) & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}recurrent\_\allowbreak{}2223222} (conditional; instance requires counterexample to the Curling Number Conjecture) \\
Theorem~\ref{thm:missing-232223}: Seeds omitting $2,3,2,2,2,3$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}missing\_\allowbreak{}232223\_\allowbreak{}int} \\
Corollary~\ref{cor:missing-2223}: Seeds omitting $2,2,2,3$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}missing\_\allowbreak{}three\_\allowbreak{}twos\_\allowbreak{}then\_\allowbreak{}three} \\
Corollary~\ref{cor:no-adj-23}: Seeds omitting $2,3$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}adjacent\_\allowbreak{}two\_\allowbreak{}three} \\
Corollary~\ref{thm:missing-32223}: Binary $\{2,3\}$ seeds omitting $3,2,2,2,3$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}missing\_\allowbreak{}32223} \\
Corollary~\ref{thm:no-consec-large}: Seeds with no consecutive values $x, x+1 \ge 2$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}curling\_\allowbreak{}number\_\allowbreak{}conjecture\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}consecutive\_\allowbreak{}large\_\allowbreak{}values} \\
Theorem~\ref{thm:high-excursions-agree}: Agreement of high excursions after a low letter & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}high\_\allowbreak{}excursions\_\allowbreak{}agree} \\
Theorem~\ref{thm:fourth-power-85}: Upper bound $|Y| \le \val{fourth_power_bound}$ on terminal fourth-power roots & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}fourth\_\allowbreak{}power\_\allowbreak{}root\_\allowbreak{}le\_\allowbreak{}eighty\_\allowbreak{}five} \\
Theorem~\ref{thm:binary-run-crossing}: Crossing cubes in $\val{p2_run_len}$-step $\{2,3\}$-runs & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}binary\_\allowbreak{}run\_\allowbreak{}has\_\allowbreak{}crossing\_\allowbreak{}cube} \\
Theorem~\ref{thm:bounded-cube-periods}: Unbounded late $k = 3$ cube periods & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}bounded\_\allowbreak{}exact\_\allowbreak{}three\_\allowbreak{}periods} \\
Theorem~\ref{thm:squares-13}: Eventual terminal squares of root length $\le 13$ & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}eventual\_\allowbreak{}squares\_\allowbreak{}thirteen} \\
Theorem~\ref{thm:record-root}: Bare-cube escape from a record cube & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}from\_\allowbreak{}record\_\allowbreak{}root} \\
Theorem~\ref{thm:cube-record-iff}: $2p$-window equivalence after a binary record cube & Lean Kernel & \texttt{Curling\allowbreak{}Number\allowbreak{}Partial.\allowbreak{}reaches\_\allowbreak{}one\_\allowbreak{}after\_\allowbreak{}cube\_\allowbreak{}record\_\allowbreak{}iff} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

The public repository \url{https://github.com/mathdiscoveries/curling-number-conjecture-partial} holds the Lean~4.35 files and \texttt{compute.py}, the companion page all editions. AI systems handled discovery, formalization, and drafting. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{b1_len}{13}{%
  \ifstrequal{#1}{b2_len}{40}{%
  \ifstrequal{#1}{bin_witness_cube_p}{1}{%
  \ifstrequal{#1}{bin_witness_dep_i}{2}{%
  \ifstrequal{#1}{bin_witness_len}{8}{%
  \ifstrequal{#1}{c1_len}{21}{%
  \ifstrequal{#1}{c2_len}{85}{%
  \ifstrequal{#1}{c3_len}{341}{%
  \ifstrequal{#1}{census_cov_2223}{15{,}051}{%
  \ifstrequal{#1}{census_cov_232223}{28{,}828}{%
  \ifstrequal{#1}{census_cov_32223}{24{,}214}{%
  \ifstrequal{#1}{census_cov_yiyu}{7,850}{%
  \ifstrequal{#1}{census_max_len}{14}{%
  \ifstrequal{#1}{census_total_seeds}{32{,}766}{%
  \ifstrequal{#1}{fourth_power_bound}{85}{%
  \ifstrequal{#1}{gij_bare_steps}{2}{%
  \ifstrequal{#1}{gij_hit_stage}{46}{%
  \ifstrequal{#1}{gij_horizon_lhs}{8}{%
  \ifstrequal{#1}{gij_horizon_rhs}{14}{%
  \ifstrequal{#1}{gij_record_period}{4}{%
  \ifstrequal{#1}{gij_record_stage}{44}{%
  \ifstrequal{#1}{gij_two_p}{8}{%
  \ifstrequal{#1}{l14_cov_232223}{14,183}{%
  \ifstrequal{#1}{l14_cov_32223}{11,690}{%
  \ifstrequal{#1}{l14_cov_yiyu}{3,272}{%
  \ifstrequal{#1}{l14_pct_232223}{86.6}{%
  \ifstrequal{#1}{l14_pct_32223}{71.4}{%
  \ifstrequal{#1}{l14_pct_yiyu}{20.0}{%
  \ifstrequal{#1}{l14_total}{16,384}{%
  \ifstrequal{#1}{p2_overshoot_k}{4}{%
  \ifstrequal{#1}{p2_overshoot_len}{41}{%
  \ifstrequal{#1}{p2_run_len}{42}{%
  \ifstrequal{#1}{p3_overshoot_k}{5}{%
  \ifstrequal{#1}{p3_overshoot_len}{342}{%
  \ifstrequal{#1}{tail_census_max_len}{12}{%
  \ifstrequal{#1}{tail_max_32223_12}{10}{%
  \ifstrequal{#1}{tail_max_all_12}{112}{%
  \ifstrequal{#1}{transfer_steps_verified}{6}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{b1_len}{thirteen}{%
  \ifstrequal{#1}{b2_len}{forty}{%
  \ifstrequal{#1}{bin_witness_cube_p}{one}{%
  \ifstrequal{#1}{bin_witness_dep_i}{two}{%
  \ifstrequal{#1}{bin_witness_len}{eight}{%
  \ifstrequal{#1}{c1_len}{twenty-one}{%
  \ifstrequal{#1}{c2_len}{eighty-five}{%
  \ifstrequal{#1}{c3_len}{three hundred forty-one}{%
  \ifstrequal{#1}{census_cov_2223}{fifteen thousand fifty-one}{%
  \ifstrequal{#1}{census_cov_232223}{twenty-eight thousand eight hundred twenty-eight}{%
  \ifstrequal{#1}{census_cov_32223}{twenty-four thousand two hundred fourteen}{%
  \ifstrequal{#1}{census_max_len}{fourteen}{%
  \ifstrequal{#1}{census_total_seeds}{thirty-two thousand seven hundred sixty-six}{%
  \ifstrequal{#1}{fourth_power_bound}{eighty-five}{%
  \ifstrequal{#1}{gij_bare_steps}{two}{%
  \ifstrequal{#1}{gij_hit_stage}{forty-six}{%
  \ifstrequal{#1}{gij_horizon_lhs}{eight}{%
  \ifstrequal{#1}{gij_horizon_rhs}{fourteen}{%
  \ifstrequal{#1}{gij_record_period}{four}{%
  \ifstrequal{#1}{gij_record_stage}{forty-four}{%
  \ifstrequal{#1}{gij_two_p}{eight}{%
  \ifstrequal{#1}{p2_overshoot_k}{four}{%
  \ifstrequal{#1}{p2_overshoot_len}{forty-one}{%
  \ifstrequal{#1}{p2_run_len}{forty-two}{%
  \ifstrequal{#1}{p3_overshoot_k}{five}{%
  \ifstrequal{#1}{p3_overshoot_len}{three hundred forty-two}{%
  \ifstrequal{#1}{tail_census_max_len}{twelve}{%
  \ifstrequal{#1}{tail_max_32223_12}{ten}{%
  \ifstrequal{#1}{tail_max_all_12}{one hundred twelve}{%
  \ifstrequal{#1}{transfer_steps_verified}{six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}